\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\Jac}{Jac}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Ch}[2]{\Gamma_{#1}^{#2}}
\newcommand{\iv}[1]{[\,#1\,]}

\tikzset{vx/.style={circle,fill=black,inner sep=1.6pt},
         sx/.style={circle,draw=black,fill=white,inner sep=1.6pt}}

\title[Jacobians of simple graphs of exponent dividing eight]{Jacobians of simple graphs of exponent dividing eight}

\author{Sidhartha Mani}
\author{Pranjal Mittal}
\address{Coresource AI, Inc., San Francisco, CA, USA}
\email[S. Mani]{sid@coresource.ai}
\email[P. Mittal]{pranjal@coresource.ai}

\subjclass[2020]{05C50, 05C40, 20K01}
\keywords{Jacobian of a graph, critical group, sandpile group, graph Laplacian, simple graph}

\begin{document}

\begin{abstract}
We determine all finite connected simple graphs whose Jacobian is annihilated by $8$: these
are the graphs each of whose blocks is an edge, a cycle of length $4$ or $8$, the complete
graph $K_8$, one of two subdivisions of $K_4$, or a member of three infinite families of
chains of complete bipartite graphs $K_{2,2}$. As a consequence, for integers $h,a,u\ge0$
the group $(\Z/8\Z)^h\times(\Z/4\Z)^a\times(\Z/2\Z)^u$ is the Jacobian of a simple graph
if and only if $u\le 2h$ and $u\ne 2h-1$. This answers, for groups of exponent dividing
$8$, the question of Gaudet, Jensen, Ranganathan, Wawrykow and Weisman of which finite
abelian groups are Jacobians of simple graphs. The proof studies the matrix
$8L_v^{-1}$, where $L_v$ is a reduced Laplacian; it is integral exactly when the
Jacobian is annihilated by $8$, and its entries are integer-valued potentials whose
arithmetic determines the graph.
All results of the paper have been formalized and checked in the Lean~4 proof
assistant with the Mathlib library~\cite{Jac8Lean}.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a finite connected graph with Laplacian $L$. The \emph{Jacobian} $\Jac(G)$ of
$G$, also called its critical group or sandpile group, is the torsion subgroup of the
cokernel of $L$ over the integers. It is a finite abelian group whose order is the number
of spanning trees of $G$; see \cite{BHN97,Big99,BN07,Lor08}. We write $\Z/n$ for
$\Z/n\Z$.

Every finite abelian group is the Jacobian of a graph with multiple edges. For simple
graphs the situation is different. Since the cycle $C_n$ has Jacobian $\Z/n$ for
$n\ge3$ and Jacobians are multiplicative over one-point unions, every direct sum of
cyclic groups of order at least $3$ is the Jacobian of a simple graph, and the difficulty
lies in the factors $\Z/2$. Gaudet, Jensen, Ranganathan, Wawrykow and Weisman
\cite{GJRWW18} asked:

\begin{quote}
\emph{Which finite abelian groups occur as the Jacobian of a simple graph?}
\end{quote}

They proved that $(\Z/2)^k$ is not the Jacobian of a simple graph for any $k\ge1$
\cite[Theorem~5]{GJRWW18}, and that for every finite abelian group $H$ there is a number
$k_H$ such that $(\Z/2)^k\times H$ is not the Jacobian of a simple graph for any $k>k_H$
\cite[Theorem~6]{GJRWW18}. They also found by a computer search that $\Z/2\times\Z/4$,
$(\Z/2)^2\times\Z/4$ and $\Z/2\times(\Z/4)^2$ are not Jacobians of simple graphs
\cite[Proposition~35]{GJRWW18}.

In this paper we answer the question for all groups annihilated by $8$. In fact we
determine all the graphs. Throughout, \emph{graph} means finite simple undirected graph.
A \emph{block} of a connected graph is a maximal connected subgraph without a cut vertex;
a block is either a single edge or a $2$-connected graph on at least three vertices, and
a graph with one vertex has no blocks.

The following graphs appear in the statement; see Figure~\ref{fig:graphs}. We write $C_n$
for the cycle of length $n$, $K_n$ for the complete graph and $K_{s,t}$ for the complete
bipartite graph.
\begin{itemize}
\item $D$ is the graph obtained from $K_4$ by subdividing every edge once. It has $10$
vertices and $12$ edges.
\item $F$ is the graph obtained from $K_4$ by subdividing each of two disjoint edges
twice. It has $8$ vertices and $10$ edges.
\item For $m\ge2$ and $e\in\{0,1,2\}$, the \emph{chain} $\Ch{m}{e}$ has $2m$ vertices
$x_1,y_1,\dots,x_m,y_m$. The pairs $\Lambda_i=\{x_i,y_i\}$ are its \emph{layers}. Its
edges are the four edges between $\Lambda_i$ and $\Lambda_{i+1}$ for $1\le i<m$, together
with the edge $x_1y_1$ if $e\ge1$ and the edge $x_my_m$ if $e=2$.
\end{itemize}
Thus $\Ch{2}{0}=C_4$, $\Ch{2}{1}$ is $K_4$ minus an edge, $\Ch{2}{2}=K_4$ and
$\Ch{3}{0}=K_{2,4}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92]
\begin{scope}
\coordinate (a) at (90:1.5); \coordinate (b) at (210:1.5); \coordinate (c) at (330:1.5);
\coordinate (o) at (0,0);
\draw (a)--(b)--(c)--(a) (o)--(a) (o)--(b) (o)--(c);
\foreach \p in {a,b,c,o} \node[vx] at (\p) {};
\foreach \p/\q in {a/b,b/c,c/a,o/a,o/b,o/c} \node[sx] at ($(\p)!0.5!(\q)$) {};
\node at (0,-1.45) {$D$};
\end{scope}
\begin{scope}[xshift=4.3cm]
\coordinate (l) at (-1.5,0); \coordinate (r) at (1.5,0);
\coordinate (t) at (0,1.1); \coordinate (u) at (0,-1.1);
\draw (l)--(t)--(r)--(u)--(l);
\draw (l)--(r);
\draw (t) .. controls (2.9,2.0) and (2.9,-2.0) .. (u)
  node[sx,pos=0.36] {} node[sx,pos=0.64] {};
\foreach \p in {l,r,t,u} \node[vx] at (\p) {};
\node[sx] at (-0.5,0) {}; \node[sx] at (0.5,0) {};
\node at (0,-1.45) {$F$};
\end{scope}
\begin{scope}[xshift=8.2cm]
\foreach \i in {0,1,2,4} {
  \coordinate (x\i) at (\i*1.15,0.6); \coordinate (y\i) at (\i*1.15,-0.6); }
\foreach \i/\j in {0/1,1/2} \draw (x\i)--(x\j) (x\i)--(y\j) (y\i)--(x\j) (y\i)--(y\j);
\draw (x2)--++(0.45,0) (x2)--++(0.45,-0.47) (y2)--++(0.45,0) (y2)--++(0.45,0.47);
\draw (x4)--++(-0.45,0) (x4)--++(-0.45,-0.47) (y4)--++(-0.45,0) (y4)--++(-0.45,0.47);
\node at (3.45,0) {$\cdots$};
\draw[dashed] (x0)--(y0) (x4)--(y4);
\foreach \i in {0,1,2,4} { \node[vx] at (x\i) {}; \node[vx] at (y\i) {}; }
\node[above] at (x0) {\small $x_1$}; \node[below] at (y0) {\small $y_1$};
\node[above] at (x4) {\small $x_m$}; \node[below] at (y4) {\small $y_m$};
\node at (2.3,-1.45) {$\Ch{m}{e}$};
\end{scope}
\end{tikzpicture}
\caption{The graphs $D$ and $F$ (white vertices are the subdivision vertices) and the
chain $\Ch{m}{e}$; of the two dashed edges, $e$ are present.}
\label{fig:graphs}
\end{figure}

\begin{theorem}\label{thm:graphs}
Let $G$ be a finite connected simple graph. Then $8\Jac(G)=0$ if and only if every block
of $G$ is one of the following graphs:
\[
K_2,\qquad C_4,\qquad C_8,\qquad K_8,\qquad D,\qquad F,\qquad \Ch{m}{e}\ \
(m\ge2,\ e\in\{0,1,2\}).
\]
The Jacobian of $G$ is the direct sum of the Jacobians of its blocks, and these are given
in Table~\ref{tab:jac}.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{llc}
\toprule
Block & Jacobian & $2h-u$ \\
\midrule
$K_2$ & $0$ & $0$ \\
$C_4$ & $\Z/4$ & $0$ \\
$C_8$ & $\Z/8$ & $2$ \\
$K_8$ & $(\Z/8)^6$ & $12$ \\
$D$ & $\Z/2\times(\Z/8)^2$ & $3$ \\
$F$ & $(\Z/8)^2$ & $4$ \\
$\Ch{m}{0}$, $m$ even & $\Z/4\times(\Z/8)^{m-2}$ & $2m-4$ \\
$\Ch{m}{0}$, $m$ odd & $(\Z/2)^2\times(\Z/8)^{m-2}$ & $2m-6$ \\
$\Ch{m}{1}$ & $(\Z/8)^{m-1}$ & $2m-2$ \\
$\Ch{m}{2}$, $m$ even & $(\Z/4)^2\times(\Z/8)^{m-2}$ & $2m-4$ \\
$\Ch{m}{2}$, $m$ odd & $\Z/2\times(\Z/8)^{m-1}$ & $2m-3$ \\
\bottomrule
\end{tabular}
\medskip
\caption{The blocks whose Jacobian is annihilated by $8$. In the last column $h$ and $u$
are the numbers of factors $\Z/8$ and $\Z/2$.}
\label{tab:jac}
\end{table}

\begin{theorem}\label{thm:groups}
Let $h,a,u\ge0$ be integers. The group
\[
(\Z/8)^h\times(\Z/4)^a\times(\Z/2)^u
\]
is the Jacobian of a finite connected simple graph if and only if
\[
u\le 2h\qquad\text{and}\qquad u\ne 2h-1 .
\]
\end{theorem}

For $h=0$ the condition reads $u=0$. For $h=1,2,3$ the admissible values of $u$ are
$\{0,2\}$, $\{0,1,2,4\}$ and $\{0,1,2,3,4,6\}$, respectively. There is no condition on $a$.

\begin{corollary}\label{cor:known}
\begin{enumerate}
\item[(a)] For $a\ge0$ and $u\ge1$ the group $(\Z/4)^a\times(\Z/2)^u$ is not the
Jacobian of a simple graph.
\item[(b)] Let $H=(\Z/8)^h\times(\Z/4)^a$. Then $(\Z/2)^k\times H$ is the Jacobian of a
simple graph if and only if $k\le 2h$ and $k\ne 2h-1$. In particular the least number
$k_H$ with the property of \cite[Theorem~6]{GJRWW18} is $k_H=2h$.
\end{enumerate}
\end{corollary}

Part~(a) contains \cite[Theorem~5]{GJRWW18} and the three groups of
\cite[Proposition~35]{GJRWW18}. The case $h=1$, $a=0$ of part~(b) states that
$\Z/8\times(\Z/2)^k$ is the Jacobian of a simple graph exactly when $k\in\{0,2\}$; this
answers the first question of Research Project~4 of Glass and Kaplan \cite{GK20}, and was
obtained independently by He \cite{He26}.

The chains $\Ch{m}{1}$ are $2$-connected and have Jacobian $(\Z/8)^{m-1}$. Hence
$2$-connected graphs can have Jacobian $(\Z/8)^k$ with $k$ arbitrarily large, in contrast
with \cite[Conjecture~36]{GJRWW18}. This was observed by Nifa \cite{Nif26a}, who
constructed for every $r\ge1$ a $2$-connected simple planar graph with $2r+2$ vertices,
$4r+1$ edges and Jacobian $(\Z/8)^r$; the graph $\Ch{r+1}{1}$ has these parameters.
Nifa \cite{Nif26b} also showed that for every $b\le7$ there are only finitely many
$2$-connected simple graphs whose Jacobian has exponent at most $b$, determined them, and
showed that this fails for $b=8$. In particular the $2$-connected simple graphs whose
Jacobian is annihilated by $4$ are $C_4$ and $K_4$, from which Corollary~\ref{cor:known}(a)
also follows. Our results determine all graphs at the first exponent, $8$, where there are
infinitely many.

\subsection*{Method}
Let $v$ be a vertex of $G$ and $L_v$ the Laplacian with the row and column of $v$ deleted.
The Jacobian is annihilated by $8$ exactly when the matrix $H=8L_v^{-1}$ is integral. The
column of $H$ at a vertex $i$ is the potential of the electrical network $G$, with unit
resistances, when a current of $8$ enters at $i$ and leaves at $v$. By the maximum
principle these integer potentials take few values, and they sum to $8$ over the
neighbours $i$ of $v$. In a $2$-connected graph this bounds the degree of $v$ by $7$ and
leaves finitely many possibilities for the matrix $M$ of potentials among the neighbours
of $v$. We then use that $H$ is integral also at pairs of vertices lying in different
components of the graph that remains when $v$ and its neighbours are deleted. Together
with the harmonic measure of these components this determines the graph: it has maximum
degree at most $4$ unless it is $K_8$, at maximum degree $4$ it is a chain, and at maximum
degree $3$ it is one of four graphs.

It is essential that the whole group is annihilated by $8$, and not only its $2$-primary
part; see Remark~\ref{rem:odd}.

\subsection*{Formalization}
All statements of this paper are formalized in Lean~4 (version 4.36.0) using
Mathlib, and the formalization is available at~\cite{Jac8Lean}. The proofs contain no
\texttt{sorry} and no \texttt{native\_decide}, and the main theorems depend only on the
standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Theorem~\ref{thm:graphs} is \texttt{Jac8.exponent\_eight\_iff} and
Theorem~\ref{thm:groups} is \texttt{Jac8.jacobian\_groups}. The definitions of the
Jacobian, of blocks and of the graphs $D$, $F$ and $\Ch{m}{e}$ used there agree with
those of Section~\ref{sec:prelim}.

\subsection*{Organization}
Section~\ref{sec:prelim} contains the preliminaries. Section~\ref{sec:list} computes the
Jacobians of Table~\ref{tab:jac}. Sections~\ref{sec:potentials} and~\ref{sec:boundary}
study the matrix $H$ at a vertex of maximum degree, and Sections~\ref{sec:four}
and~\ref{sec:three} treat maximum degree four and three. Section~\ref{sec:proofs} contains
the proofs of the theorems.

\section{Preliminaries}\label{sec:prelim}

\subsection{The Jacobian}
Let $G$ be a connected graph with vertex set $V$ and $n=|V|$. We write $x\sim y$ if $x$
and $y$ are adjacent, $N(x)$ for the set of neighbours of $x$ and $\deg(x)=|N(x)|$. For a
statement $S$ we put $\iv{S}=1$ if $S$ holds and $\iv{S}=0$ otherwise. Let $e_x$,
$x\in V$, be the standard basis of $\Z^V$ and $\one$ the all-ones vector. The Laplacian
$L$ of $G$ acts on $z\in\R^V$ by
\[
(Lz)(x)=\sum_{y\sim x}\bigl(z(x)-z(y)\bigr).
\]
It is symmetric, $L\one=0$, and $z\T Lz=\sum_{xy\in E}(z(x)-z(y))^2$, so that the kernel
of $L$ is spanned by $\one$. A function $z$ is \emph{harmonic} at $x$ if $(Lz)(x)=0$,
that is, if $z(x)$ is the average of $z$ over $N(x)$.

Fix $v\in V$ and let $L_v$ be the matrix obtained from $L$ by deleting the row and the
column of $v$. It is positive definite. The Jacobian of $G$ is
\[
\Jac(G)=\Z^{V\setminus v}/L_v\Z^{V\setminus v}\;\cong\;\Z^V_0/L\Z^V ,
\]
where $\Z^V_0$ is the group of integer vectors with coordinate sum $0$; the isomorphism
forgets the coordinate of $v$. In particular $\Jac(G)$ does not depend on $v$, it is
generated by the classes of the vectors $e_p-e_q$, and by the matrix-tree theorem its
order $\det L_v$ is the number $\tau(G)$ of spanning trees of $G$.

Reading the columns of $L_v$ as relations, we see that $\Jac(G)$ is the abelian group
with generators $g_x$, $x\in V$, and relations
\begin{equation}\label{eq:pres}
g_v=0,\qquad \deg(x)\,g_x=\sum_{y\sim x}g_y\quad(x\ne v).
\end{equation}

\begin{lemma}\label{lem:blocks}
The Jacobian of a connected graph is the direct sum of the Jacobians of its blocks, and
$\Jac(K_2)=0$.
\end{lemma}

\begin{proof}
Let $G$ be the union of two connected graphs $G_1$ and $G_2$ with exactly one common
vertex $v$. Then $L_v$ is the direct sum of the reduced Laplacians of $G_1$ and $G_2$ at
$v$, so $\Jac(G)\cong\Jac(G_1)\oplus\Jac(G_2)$. A connected graph with more than one block
is such a union, the blocks of $G$ being the blocks of $G_1$ and those of $G_2$; the lemma
follows by induction on the number of blocks.
\end{proof}

\subsection{Groups annihilated by \texorpdfstring{$8$}{8}}
A finite abelian group $A$ with $8A=0$ is isomorphic to $(\Z/8)^h\times(\Z/4)^a\times
(\Z/2)^u$ for unique integers $h,a,u\ge0$. We call $(h,a,u)$ the \emph{profile} of $A$.
Profiles add under direct sums, and
\begin{equation}\label{eq:profile}
|A|=2^{3h+2a+u},\qquad \dim_{\F_2}A/2A=h+a+u,\qquad |4A|=2^h .
\end{equation}
Hence $A$ is determined by the three numbers $|A|$, $\dim_{\F_2}A/2A$ and $|4A|$.

\begin{lemma}\label{lem:H}
Let $G$ be a connected graph and $v$ a vertex.
\begin{enumerate}
\item[(a)] The following are equivalent: $8\Jac(G)=0$; the matrix $H=8L_v^{-1}$ is
integral; for all vertices $p,q$ there is $z\in\Z^V$ with $Lz=8(e_p-e_q)$.
\item[(b)] $\dim_{\F_2}\Jac(G)/2\Jac(G)=\dim_{\F_2}\ker(L\bmod 2)-1$.
\item[(c)] If $8\Jac(G)=0$, then the number of factors $\Z/8$ of $\Jac(G)$ is the rank
of the matrix $H\bmod 2$ over $\F_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $8\Jac(G)=0$ means $8\Z^{V\setminus v}\subseteq L_v\Z^{V\setminus v}$, that is,
$L_v^{-1}(8e_x)$ is integral for all $x\ne v$. The third statement says that $8$
annihilates the generators $e_p-e_q$ of $\Z^V_0/L\Z^V$.

(b) The group $\Jac(G)/2\Jac(G)$ is the cokernel of the square matrix $L_v\bmod 2$, and
its dimension is the nullity of that matrix. Extending a vector by $0$ at $v$ maps
$\ker(L_v\bmod 2)$ into $\ker(L\bmod 2)$, because the rows of $L$ sum to zero. The image
is a complement of the line spanned by $\one$.

(c) Let $k=n-1$. Multiplication by $H$ induces an injective homomorphism
$\Z^{k}/L_v\Z^{k}\to\Z^{k}/8\Z^{k}$, since $Hz\in8\Z^{k}$ if and only if
$L_v^{-1}z\in\Z^k$. Its image $A'\cong\Jac(G)$ is the subgroup of $(\Z/8)^k$ generated by
the columns of $H$. Multiplication by $4$ identifies $(\Z/8)^k/2(\Z/8)^k=\F_2^k$ with
$4(\Z/8)^k$ and maps the span of the columns of $H\bmod2$ onto $4A'$. By
\eqref{eq:profile} the latter has order $2^h$.
\end{proof}

\section{The Jacobians of the listed graphs}\label{sec:list}

\begin{proposition}\label{prop:small}
For $n\ge3$ we have $\Jac(C_n)\cong\Z/n$ and $\Jac(K_n)\cong(\Z/n)^{n-2}$. Moreover
$\Jac(D)\cong\Z/2\times(\Z/8)^2$ and $\Jac(F)\cong(\Z/8)^2$.
\end{proposition}

\begin{proof}
We use the presentation \eqref{eq:pres}.

\emph{The cycle.} Let the vertices be $x_0,\dots,x_{n-1}$ in cyclic order, with root
$x_0$, and write $g_i$ for the generator at $x_i$. The relations at $x_1,\dots,x_{n-2}$
give successively $g_{i+1}=2g_i-g_{i-1}=(i+1)g_1$. The relation at $x_{n-1}$ then reads
$2(n-1)g_1=(n-2)g_1$, that is, $ng_1=0$.

\emph{The complete graph.} Let $g_1,\dots,g_{n-1}$ be the generators at the vertices
other than the root and $s=g_1+\dots+g_{n-1}$. The relations are $ng_i=s$. Their sum is
$s=0$, which may replace the last relation. Eliminating $g_{n-1}=-g_1-\dots-g_{n-2}$
leaves the generators $g_1,\dots,g_{n-2}$ with the relations $ng_i=0$.

\emph{The graph $D$.} Let $0,1,2,3$ be the vertices of $K_4$, with root $0$, and let
$p_i$ be the generator at $i$, $t_i$ the generator at the subdivision vertex between $0$
and $i$, and $y_{ij}=y_{ji}$ the generator at the subdivision vertex between $i$ and $j$,
for $i,j\in\{1,2,3\}$. For $\{i,j,l\}=\{1,2,3\}$ the relations are
\[
2t_i=p_i,\qquad 2y_{ij}=p_i+p_j,\qquad 3p_i=t_i+y_{ij}+y_{il}.
\]
Eliminate $p_i=2t_i$ and replace $y_{ij}$ by $b_{ij}=y_{ij}-t_i-t_j$. With
$s=t_1+t_2+t_3$ the relations become
\[
2b_{ij}=0,\qquad R_i:\ 4t_i-s-b_{ij}-b_{il}=0 .
\]
Since $R_1+R_2+R_3+2(b_{12}+b_{13}+b_{23})=s$, we may replace $R_3$ by $s=0$. Eliminate
$t_3=-t_1-t_2$ by this relation, $b_{13}=4t_1-b_{12}$ by $R_1$ and $b_{23}=4t_2-b_{12}$
by $R_2$. The generators $t_1,t_2,b_{12}$ remain, with the relations $2b_{12}=0$,
$8t_1-2b_{12}=0$ and $8t_2-2b_{12}=0$.

\emph{The graph $F$.} Let $0,1,2,3$ be the vertices of $K_4$, with root $0$, let the edge
$01$ be replaced by the path $0,\alpha,\beta,1$ and the edge $23$ by the path
$2,\gamma,\delta,3$. Write $g_x$ for the generator at $x$. The relations at
$\alpha,\beta,\gamma,\delta$ are
\[
2g_\alpha=g_\beta,\qquad 2g_\beta=g_\alpha+g_1,\qquad 2g_\gamma=g_2+g_\delta,\qquad
2g_\delta=g_\gamma+g_3,
\]
and they eliminate $g_\beta=2g_\alpha$, $g_1=3g_\alpha$, $g_\delta=2g_\gamma-g_2$ and
$g_3=3g_\gamma-2g_2$. The relation $3g_1=g_\beta+g_2+g_3$ at the vertex $1$ becomes
$g_2=3g_\gamma-7g_\alpha$ and eliminates $g_2$. The relations $3g_2=g_1+g_\gamma$ and
$3g_3=g_1+g_\delta$ at the vertices $2$ and $3$ become
\[
8g_\gamma-24g_\alpha=0,\qquad 32g_\alpha-8g_\gamma=0 .
\]
Their sum is $8g_\alpha=0$, and then $8g_\gamma=0$.
\end{proof}

We turn to the chains. Let $\Gamma=\Ch{m}{e}$ and put
\[
\varepsilon_1=\iv{e\ge1},\qquad \varepsilon_m=\iv{e=2},\qquad
\varepsilon_i=1\quad(1<i<m),\qquad \lambda_i=2+2\varepsilon_i .
\]
For $1\le i\le m$ let $E_i=e_{x_i}+e_{y_i}$ and $A_i=e_{x_i}-e_{y_i}$. A direct
computation gives
\begin{equation}\label{eq:chainL}
L\Bigl(\sum_i c_iE_i\Bigr)=\sum_i 2\bigl((c_i-c_{i-1})+(c_i-c_{i+1})\bigr)E_i,
\qquad LA_i=\lambda_iA_i ,
\end{equation}
where $c_0=c_1$ and $c_{m+1}=c_m$. In other words, on the span of the $E_i$ the Laplacian
of $\Gamma$ is twice the Laplacian of the path with $m$ vertices.

\begin{proposition}\label{prop:chain}
For all $m\ge2$ and $e\in\{0,1,2\}$ the Jacobian of $\Ch{m}{e}$ is annihilated by $8$
and is the group given in Table~\ref{tab:jac}.
\end{proposition}

\begin{proof}
\emph{Annihilation by $8$.} Let $p\in\Lambda_i$ and $q\in\Lambda_j$ with $i\le j$. Then
$e_p=\frac12(E_i+\sigma A_i)$ and $e_q=\frac12(E_j+\sigma'A_j)$ with signs
$\sigma,\sigma'$, so that
\[
8(e_p-e_q)=4(E_i-E_j)+4\sigma A_i-4\sigma'A_j .
\]
Let $c_t=0$ for $t\le i$, $c_t=-2(t-i)$ for $i\le t\le j$ and $c_t=-2(j-i)$ for $t\ge j$.
By \eqref{eq:chainL},
\begin{equation}\label{eq:chainz}
z=\sum_tc_tE_t+\frac{4\sigma}{\lambda_i}A_i-\frac{4\sigma'}{\lambda_j}A_j
\qquad\text{satisfies}\qquad Lz=8(e_p-e_q),
\end{equation}
and $z$ is integral because $\lambda_i,\lambda_j\in\{2,4\}$. Hence $8\Jac(\Gamma)=0$ by
Lemma~\ref{lem:H}(a).

\emph{The order.} The vectors $E_i,A_i$ form a basis of $\R^V$. By \eqref{eq:chainL} the
nonzero eigenvalues of $L$ are the $\lambda_i$ and the doubles of the $m-1$ nonzero
eigenvalues of the Laplacian of the path. For a connected graph with $n$ vertices the
product of the nonzero Laplacian eigenvalues is $n$ times the number of spanning trees
\cite[Chapter~6]{Big93}; for the path this product is $m$. Therefore
\[
2m\,\tau(\Gamma)=2^{m-1}m\prod_{i=1}^m\lambda_i=2^{m-1}m\cdot4^{m-2}\cdot2^{2+e},
\qquad |\Jac(\Gamma)|=\tau(\Gamma)=2^{3m-4+e}.
\]

\emph{The $2$-rank.} Let $r=\dim_{\F_2}\Jac(\Gamma)/2\Jac(\Gamma)$. For $z\in\F_2^V$ let
$s_i=z(x_i)+z(y_i)$. Since every vertex has two neighbours in each adjacent layer, and
the degrees are even except at the ends of the end edges, $z$ lies in $\ker(L\bmod2)$ if
and only if
\begin{equation}\label{eq:chains}
s_2=\varepsilon_1s_1,\qquad s_{i-1}+s_{i+1}=0\ \ (1<i<m),\qquad s_{m-1}=\varepsilon_ms_m .
\end{equation}
The first two conditions give $s_i=s_1$ for odd $i$ and $s_i=\varepsilon_1s_1$ for even
$i$. The last condition then allows $s_1=1$ exactly when $\varepsilon_1\varepsilon_m=1$
for even $m$, and when $\varepsilon_1=\varepsilon_m$ for odd $m$. Given the $s_i$, there
is one free coordinate in each layer. By Lemma~\ref{lem:H}(b),
\[
r=m-1+\delta,\qquad \delta=\iv{m\text{ even and }e=2}+\iv{m\text{ odd and }e\ne1}.
\]

\emph{The number of factors $\Z/8$.} Take $v=x_1$ and let $q\ne x_1$. The column of
$H=8L_v^{-1}$ at $q$ is the restriction to $V\setminus v$ of $z_q-z_q(x_1)\one$, where
$Lz_q=8(e_q-e_{x_1})$. By \eqref{eq:chainz}, with the roles of $p$ and $q$ exchanged, and
since $A_t\equiv E_t$ and $4/\lambda_t\equiv\varepsilon_t$ modulo $2$, we have
$z_q\equiv\varepsilon_1E_1+\varepsilon_jE_j\pmod 2$ for $q\in\Lambda_j$ with $j\ge2$. For
$q=y_1$ we have $z_q=-(8/\lambda_1)A_1\equiv0$. Let $u_t$ be the restriction of $E_t$ to
$V\setminus v$, for $2\le t\le m$, and $\sigma=u_2+\dots+u_m$, which is congruent modulo $2$ to the restriction
of $E_1+\one$. Modulo $2$ the columns of $H$ are therefore $0$ and
\[
w_j=\varepsilon_ju_j+\varepsilon_1\sigma\qquad(2\le j\le m),
\]
and by Lemma~\ref{lem:H}(c) the number $h$ of factors $\Z/8$ is the rank of
$w_2,\dots,w_m$. The vectors $u_2,\dots,u_m$ are linearly independent.
\begin{itemize}
\item If $e=0$, then $w_j=u_j$ for $j<m$ and $w_m=0$, so $h=m-2$.
\item If $e=1$, then $w_m=\sigma$ and $w_j=u_j+\sigma$ for $j<m$, so the $w_j$ span all
$u_t$ and $h=m-1$.
\item If $e=2$, then $w_j=u_j+\sigma$ for all $j$ and $\sum_jw_j=m\sigma$. If $m$ is odd,
then $\sigma$ and hence all $u_t$ lie in the span, and $h=m-1$. If $m$ is even, then
$\sum_jw_j=0$, while $w_2,\dots,w_{m-1}$ are linearly independent, and $h=m-2$.
\end{itemize}

\emph{The group.} Let $(h,a,u)$ be the profile. By \eqref{eq:profile},
$a=(3m-4+e)-r-2h$ and $u=r-h-a$. Inserting the values of $r$ and $h$ gives the profiles
$(m-2,1,0)$ and $(m-2,0,2)$ for $e=0$ and $m$ even or odd, $(m-1,0,0)$ for $e=1$, and
$(m-2,2,0)$ and $(m-1,0,1)$ for $e=2$ and $m$ even or odd.
\end{proof}

\section{Integral potentials at a vertex of maximum degree}\label{sec:potentials}

In Sections~\ref{sec:potentials}--\ref{sec:three} we fix the following notation.

\begin{quote}
$B$ is a $2$-connected graph on at least three vertices with $8\Jac(B)=0$, and $v$ is a
vertex of maximum degree $d$. We put $N=N(v)$ and $U=V\setminus(\{v\}\cup N)$, and call
$N$ the \emph{boundary} and $U$ the \emph{interior}. The matrix $H=8L_v^{-1}$ is integral
by Lemma~\ref{lem:H}, and $M=H[N,N]$ is its principal submatrix on $N$.
\end{quote}

For $i\in N$ let $f_i\colon V\to\Z$ be given by $f_i(x)=H_{xi}$ for $x\ne v$ and
$f_i(v)=0$. Thus $M_{ij}=f_i(j)=f_j(i)$.

\begin{lemma}\label{lem:f}
Let $i\in N$.
\begin{enumerate}
\item[(a)] $Lf_i=8e_i-8e_v$; in particular $f_i$ is harmonic outside $\{i,v\}$.
\item[(b)] $1\le f_i(x)\le M_{ii}-1$ for all $x\notin\{i,v\}$.
\item[(c)] $\sum_{j\in N}f_j(x)=8$ for all $x\ne v$.
\item[(d)] $\sum_{xy\in E}(f_i(x)-f_i(y))^2=8M_{ii}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $x\ne v$ this is $L_vH=8I$, and the value at $v$ follows because the entries of
$Lf_i$ sum to zero.

(b) Let $S$ be the set where $f_i$ attains its maximum. By (a), $(Lf_i)(v)<0$, so
$v\notin S$. If $x\in S$ and $x\ne i$, then $f_i$ is harmonic at $x$ and all neighbours of
$x$ lie in $S$. Since $B-i$ is connected, this would give $v\in S$. Hence $S=\{i\}$. In
the same way the minimum is attained only at $v$, using that $B-v$ is connected. The claim
follows since $f_i$ is integer-valued and $f_i(v)=0$.

(c) The rows of $L$ sum to zero, so $L_v\one$ is the indicator vector of $N$. Applying $H$
gives $\sum_{j\in N}H_{xj}=8$.

(d) By (a), $f_i\T Lf_i=8f_i(i)-8f_i(v)=8M_{ii}$.
\end{proof}

By (b) and (c) the matrix $M$ is a symmetric matrix of positive integers with all row
sums $8$, whose diagonal entries are strictly larger than the other entries of their rows.

\begin{lemma}\label{lem:deg}
We have $d\le7$, and if $d=7$ then $B\cong K_8$. If $d\le6$, then $3\le M_{ii}\le9-d$ for
all $i\in N$.
\end{lemma}

\begin{proof}
Row $i$ of $M$ consists of $M_{ii}\ge2$ and $d-1$ entries between $1$ and $M_{ii}-1$, and
it sums to $8$. Hence $M_{ii}\le9-d$ and $d\le7$. If $M_{ii}=2$, then $d=7$.

Let $d=7$. Then $M_{ii}=2$ for all $i\in N$, and by Lemma~\ref{lem:f}(b), $f_i$ takes the
value $1$ at all vertices other than $i$ and $v$. Harmonicity at such a vertex $x$ reads
$\deg(x)=\sum_{y\sim x}f_i(y)=\deg(x)+\iv{x\sim i}-\iv{x\sim v}$, so $x\sim i$ if and only
if $x\sim v$. Applied to $x\in N$ and all $i$, this shows that $\{v\}\cup N$ is a set of
$8$ pairwise adjacent vertices. Each of them has degree $7$, the maximum degree, so they
have no further neighbours, and $B=K_8$.
\end{proof}

A \emph{component} will always mean a connected component of the subgraph $B[U]$ induced
on the interior. A component $K$ \emph{touches} $i\in N$ if some vertex of $K$ is adjacent
to $i$. Since $B$ is connected, the vertices of $K$ are not adjacent to $v$ and $B$ has no
cut vertex, every component touches at least two elements of $N$.

Order the rows and columns of $L_v$ by $N,U$ and write
\[
L_v=\begin{pmatrix}L_N&-C\T\\-C&R\end{pmatrix},\qquad P=R^{-1}C ,
\]
so that $C_{xi}=\iv{x\sim i}$ for $x\in U$, $i\in N$. The matrix $R$ is positive definite,
and it is block diagonal with respect to the components. For $x\in U$ let $p_x=(p_{xi})_{i
\in N}$ be the row of $P$ at $x$; for $i\in N$ we put $p_i=e_i\T$.

\begin{lemma}\label{lem:harm}
\begin{enumerate}
\item[(a)] For each $i\in N$ the function $x\mapsto p_{xi}$ on $N\cup U$ is harmonic at
every vertex of $U$.
\item[(b)] For $x\in U$ the entries of $p_x$ are nonnegative and sum to $1$, and
$p_{xi}>0$ if and only if the component of $x$ touches $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $b\in\R^N$ the vector $z=(b,Pb)$ satisfies $RPb-Cb=0$, which says that $z$ is
harmonic at every vertex of $U$; recall that the vertices of $U$ are not adjacent to $v$.
Moreover $Pb$ is the only vector with this property, since $R$ is invertible.

(b) For $b=\one$ the constant function is harmonic, so $P\one=\one$. Let $b=e_i$ and let
$K$ be a component. If $z$ attains its minimum over $K$ at $x$ and this minimum is at
most $0$, then, the boundary values being nonnegative, all neighbours of $x$ have the
same value; repeating the argument, $z$ is constant on $K$ and takes the same value at all
boundary vertices touched by $K$. Hence $z\ge0$ on $K$, and if $z$ vanishes somewhere on
$K$, then $K$ does not touch $i$. Conversely, if $K$ does not touch $i$, then $z=0$ on $K$
by uniqueness.
\end{proof}

\begin{lemma}\label{lem:blockinv}
\begin{enumerate}
\item[(a)] $H[U,N]=PM$ and $H[U,U]=8R^{-1}+PMP\T$, and $8M^{-1}=L_N-C\T P$.
\item[(b)] For $x\in U$ the vector $f(x)=(f_i(x))_{i\in N}$ equals $p_xM$. If $x,y\in U$
lie in different components, then
\begin{equation}\label{eq:mixed}
p_xMp_y\T=H_{xy}\in\Z .
\end{equation}
\item[(c)] For distinct $i,j\in N$ let $c_{ij}=-8(M^{-1})_{ij}$. Then
\begin{align}
c_{ij}&=\iv{i\sim j}+\sum_{x\in U,\;x\sim i}p_{xj}, \label{eq:cond}\\
\sum_{j\ne i}c_{ij}&=\deg(i)-1-\sum_{x\in U,\;x\sim i}p_{xi}. \label{eq:condsum}
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the formula for the inverse of a block matrix, the Schur complement of $R$ in
$L_v$ being $L_N-C\T R^{-1}C$. (b) follows from (a), since $(R^{-1})_{xy}=0$ for $x,y$ in
different components. In (c), \eqref{eq:cond} is the entry $(i,j)$ of $L_N-C\T P$. The
diagonal entry of this matrix at $i$ is $\deg(i)-\sum_{x\sim i}p_{xi}$, and its rows sum
to $1$ because the rows of $M$ sum to $8$. This gives \eqref{eq:condsum}.
\end{proof}

The numbers $c_{ij}$ are the conductances of the network on $N$ which is electrically
equivalent to $B-v$. We shall use \eqref{eq:cond} and \eqref{eq:condsum} in the following
form. All terms in \eqref{eq:cond} are nonnegative. If $c_{ij}<1$, then $i\not\sim j$. If
$c_{ij}>0$ and $i\not\sim j$, then some component touches both $i$ and $j$. Finally
\begin{equation}\label{eq:condbound}
\sum_{j\ne i}c_{ij}\le\deg(i)-1\le d-1,
\end{equation}
and if the first inequality is an equality, then $i$ has no neighbour in $U$, and
$c_{ij}=\iv{i\sim j}$ for all $j$.

\section{The boundary matrix}\label{sec:boundary}

By Lemma~\ref{lem:deg} we may assume $d\le6$. If $d=2$, then $B$ is a cycle, and $B$ is
$C_4$ or $C_8$ by Proposition~\ref{prop:small}. In this section $3\le d\le6$. We put
\[
k=8-d,\qquad w_{ij}=M_{ij}-1\ge0\quad(i\ne j),\qquad \omega_i=\sum_{j\ne i}w_{ij}.
\]
Let $J$ be the all-ones matrix, $I$ the identity matrix and $L_w$ the matrix with diagonal
entries $\omega_i$ and off-diagonal entries $-w_{ij}$. Since the rows of $M$ sum to $8$,
we have $M_{ii}=9-d-\omega_i$ and
\begin{equation}\label{eq:MX}
M=J+X,\qquad X=kI-L_w .
\end{equation}
We say that the weights form a \emph{unit matching} if $\omega_i\le1$ for all $i$. Then the
pairs $\{i,j\}$ with $w_{ij}=1$ are pairwise disjoint; we call them the \emph{matched
pairs}, and the elements of $N$ in no matched pair the \emph{singletons}. The matched
pairs and the sets $\{i\}$, $i$ a singleton, are the \emph{classes}.

\begin{lemma}\label{lem:shapes}
Either the weights form a unit matching, or $d=3$ and the entries $(M_{12},M_{13},M_{23})$
of $M$ are, for a suitable numbering of $N$, one of $(3,1,1)$, $(1,2,2)$ and $(2,2,2)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:deg}, $\omega_i=9-d-M_{ii}\le6-d$. This proves the claim for $d=5$ and
$d=6$.

Let $d=4$ and suppose $\omega_i=2$, so $M_{ii}=3$. The other entries of row $i$ are at
most $2$ and sum to $5$, so they are $2,2,1$. The four edges at $v$ contribute
$9+4+4+1=18$ to the sum in Lemma~\ref{lem:f}(d). By Lemma~\ref{lem:f}(a) the differences
$f_i(i)-f_i(y)$ over the at most three neighbours $y\ne v$ of $i$ sum to $8-3=5$, so
their squares sum to at least $25/3$. These edges are different from the edges at $v$,
and $18+25/3>24=8M_{ii}$, a contradiction. Hence $\omega_i\le1$ for all $i$.

Let $d=3$ and let $b\le c\le e'$ be the entries $M_{12},M_{13},M_{23}$ in increasing
order. At the common index of the two entries $c,e'$ the diagonal entry is $8-c-e'>e'$,
so $c+2e'\le7$. With $b\ge1$ the possibilities are $(1,1,1)$, $(1,1,2)$, $(1,1,3)$,
$(1,2,2)$ and $(2,2,2)$. The first two are unit matchings.
\end{proof}

\begin{lemma}\label{lem:condmatch}
Suppose that the pairs $\{i,j\}$ with $w_{ij}>0$ are pairwise disjoint and that
$2w_{ij}<k$ for each of them. Then for distinct $i,j\in N$
\[
c_{ij}=\frac1k+\frac{8w_{ij}}{k(k-2w_{ij})}.
\]
\end{lemma}

\begin{proof}
For a pair $\pi=\{i,j\}$ with $w_\pi=w_{ij}>0$ let $\delta_\pi=e_i-e_j$. Then
$L_w=\sum_\pi w_\pi\delta_\pi\delta_\pi\T$, and the vectors $\one$ and $\delta_\pi$ are
pairwise orthogonal. By \eqref{eq:MX}, $M\one=8\one$, $M\delta_\pi=(k-2w_\pi)\delta_\pi$,
and $M$ acts as $k$ on the orthogonal complement of these vectors. Hence
\[
M^{-1}=\frac1kI-\frac1{8k}J+\sum_\pi\Bigl(\frac1{k-2w_\pi}-\frac1k\Bigr)
\frac{\delta_\pi\delta_\pi\T}{2},
\]
and the claim is $-8$ times the entry $(i,j)$ of this matrix.
\end{proof}

\begin{lemma}\label{lem:excl}
\begin{enumerate}
\item[(a)] If $d=5$, there are no matched pairs.
\item[(b)] If $d=3$, then $(M_{12},M_{13},M_{23})\ne(3,1,1)$.
\item[(c)] If $d=3$ and $(M_{12},M_{13},M_{23})=(1,2,2)$, then $B\cong\Ch{2}{1}$.
\item[(d)] If $d=3$ and $(M_{12},M_{13},M_{23})=(2,2,2)$, then $B\cong\Ch{2}{2}=K_4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $k=3$. If $\{i,j\}$ is a matched pair, then by Lemma~\ref{lem:condmatch},
$c_{ij}=3$ and $c_{il}=1/3$ for the three other $l$. Their sum is $4=d-1$, so by
\eqref{eq:condbound} all $c_{il}$ are $0$ or $1$, a contradiction.

(b) Here $k=5$ and $w_{12}=2$, so $c_{12}=1/5+16/5>2=d-1$, contradicting
\eqref{eq:condbound}.

(c) We have
\[
M=\begin{pmatrix}5&1&2\\1&5&2\\2&2&4\end{pmatrix},\qquad
8M^{-1}=\begin{pmatrix}2&0&-1\\0&2&-1\\-1&-1&3\end{pmatrix},
\]
so $c_{13}=c_{23}=1$ and $c_{12}=0$. By \eqref{eq:condbound} the vertex $3$ is adjacent to
$1$ and $2$ and has no neighbour in $U$. Since $c_{12}=0$, no component touches both $1$
and $2$. As every component touches two elements of $N$, the interior is empty, and
$1\not\sim2$. Hence $B$ is $K_4$ minus an edge.

(d) Here $M=2I+2J$ and $8M^{-1}=4I-J$, so $c_{ij}=1$ for all $i\ne j$. By
\eqref{eq:condbound} the vertices of $N$ are pairwise adjacent and have no neighbours in
$U$, so $B=K_4$.
\end{proof}

From now on we assume that the weights form a unit matching, and that there are no matched
pairs if $d=5$; by Lemmas~\ref{lem:shapes} and~\ref{lem:excl} this is the only case that
remains. Then $X$ is a nonnegative integer matrix with $X_{ij}=1$ for matched pairs,
$X_{ij}=0$ for $i,j$ in different classes, $X_{ii}=k-1$ if $i$ is matched and $X_{ii}=k$
if $i$ is a singleton. There are at least two classes, since $d\ge3$ and a class has at most two elements. By Lemma~\ref{lem:condmatch},
\begin{equation}\label{eq:cclass}
c_{ij}=\begin{cases}
\dfrac1k & \text{if $i$ and $j$ lie in different classes},\\[2ex]
\dfrac1k+\dfrac8{k(k-2)} & \text{if $\{i,j\}$ is a matched pair}.
\end{cases}
\end{equation}
For $x\in U$ we have, by Lemma~\ref{lem:blockinv}(b) and since the entries of $p_x$ sum
to $1$,
\begin{equation}\label{eq:fX}
f_j(x)=1+(p_xX)_j\qquad(j\in N).
\end{equation}

\begin{proposition}\label{prop:cross}
\begin{enumerate}
\item[(a)] A component that touches an element of a matched pair touches both.
\item[(b)] If the component of $x\in U$ touches $j$, then $f_j(x)\ge2$.
\item[(c)] There is exactly one component $T$ that touches more than one class. It touches
every class. Every $i\in N$ has exactly one neighbour $x_i$ in $T$, and
\begin{equation}\label{eq:xi}
p_{x_i,j}=\frac1k\qquad\text{for all $j$ outside the class of $i$.}
\end{equation}
\item[(d)] Every component other than $T$ touches exactly the two elements of one matched
pair. Two elements of $N$ in different classes are not adjacent.
\item[(e)] $d\le4$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\{i,j\}$ be a matched pair and let $x$ lie in a component that touches $i$ but
not $j$. Then $p_{xj}=0$ and $(p_xX)_j=p_{xi}$, and $0<p_{xi}<1$ because the component
touches at least two elements of $N$. By \eqref{eq:fX}, $f_j(x)$ is not an integer.

(b) By Lemma~\ref{lem:harm}(b), $(p_xX)_j\ge p_{xj}X_{jj}>0$, and this number is an
integer by \eqref{eq:fX}.

(c) Let $Q\ne Q'$ be classes, $i\in Q$ and $j\in Q'$. By \eqref{eq:cclass},
$0<c_{ij}<1$, so $i\not\sim j$ and some component $K$ touches $i$ and $j$. Let $x\in K$ be
a neighbour of $i$. By (a), $K$ touches all of $Q'$, and by \eqref{eq:cond} and
\eqref{eq:cclass}, $p_{xl}\le c_{il}=1/k$ for all $l\in Q'$. The column of $X$ at $j$ is
supported on $Q'$ and sums to $k$, so by (b)
\[
1\le(p_xX)_j=\sum_{l\in Q'}p_{xl}X_{lj}\le\frac1k\cdot k=1 .
\]
Hence $p_{xl}=1/k$ for all $l\in Q'$. In particular $p_{xj}=c_{ij}$, and by
\eqref{eq:cond} no other neighbour $x'\in U$ of $i$ has $p_{x'j}>0$. Therefore
\begin{equation}\label{eq:unique}
\begin{minipage}{0.86\textwidth}
$K$ is the only component touching both $Q$ and $Q'$, the vertex $i$ has exactly one
neighbour $x$ in $K$, and $p_{xl}=1/k$ for all $l\in Q'$.
\end{minipage}
\end{equation}

Call a component \emph{crossing} if it touches more than one class. Suppose that a
singleton $i$ is touched by two crossing components $K_1\ne K_2$. By \eqref{eq:unique}
they touch no common class other than $\{i\}$. Let $x\in K_1$ be adjacent to an element of
another class touched by $K_1$; then $p_{xi}=1/k$ by \eqref{eq:unique}. Let $y\in K_2$.
Since $X$ vanishes between different classes and $X_{ii}=k$,
\[
p_xMp_y\T=1+p_xXp_y\T=1+k\,p_{xi}p_{yi}=1+p_{yi},
\]
which is not an integer because $0<p_{yi}<1$. This contradicts \eqref{eq:mixed}. Hence
every singleton is touched by exactly one crossing component, and that component touches
every class, since for every other class some component touches both.

If there is a singleton, let $T$ be the crossing component touching it. If there is none,
then $d=4$ and there are exactly two classes, and we let $T$ be the component touching
both. In either case $T$ touches every class, and by \eqref{eq:unique} it is the only
crossing component. The remaining statements are \eqref{eq:unique} applied to $K=T$.

(d) A component other than $T$ touches one class and at least two elements of $N$. The
second statement was shown in the proof of (c).

(e) Let $x\in T$. By (b) and (c), $f_j(x)\ge2$ for all $j\in N$, and by
Lemma~\ref{lem:f}(c), $2d\le8$.
\end{proof}

\section{Maximum degree four}\label{sec:four}

In this section $d=4$, so $k=4$, and the weights form a unit matching. We keep the
notation of Proposition~\ref{prop:cross}.

\begin{lemma}\label{lem:local}
\begin{enumerate}
\item[(a)] There is exactly one vertex $v'\ne v$ with $N(v')=N(v)$.
\item[(b)] The set $N(v)$ is the disjoint union of two sets $S_1,S_2$ of two vertices such
that each $S\in\{S_1,S_2\}$, $S=\{s,s'\}$, is of one of the following types:
\begin{enumerate}
\item[$(\alpha)$] $N(s)=N(s')=\{v,v'\}$;
\item[$(\beta)$] $N(s)=\{v,v',s'\}$ and $N(s')=\{v,v',s\}$;
\item[$(\gamma)$] $N(s)=N(s')=\{v,v',y,y'\}$ for two distinct vertices $y,y'\in
U\setminus\{v'\}$.
\end{enumerate}
\item[(c)] No connected component of $B-\{v,v'\}$ meets both $S_1$ and $S_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x\in T$. By Proposition~\ref{prop:cross}(b),(c) and Lemma~\ref{lem:f}(c),
$f(x)=(2,2,2,2)$. Since the columns of $M$ sum to $8$, the vector $\frac14\one\T$ is a
solution of $pM=(2,2,2,2)$, and it is the only one. Hence $p_x=\frac14\one\T$ for all
$x\in T$. Let $x\in T$ be adjacent to some vertex of $N$. By Lemma~\ref{lem:harm}(a),
$p_x$ is the average of the vectors $p_y$ over the neighbours $y$ of $x$. Those in $U$ lie
in $T$ and contribute $\frac14\one\T$, so the unit vectors $e_j\T$ of the neighbours
$j\in N$ of $x$ average to $\frac14\one\T$. Thus $x$ is adjacent to all four vertices of
$N$. As $\deg(x)\le4$, $x$ has no neighbour in $T$, and since $T$ is connected,
$T=\{x\}$. We put $v'=x$. Any vertex $v''\ne v$ with $N(v'')=N(v)$ lies in $U$ and in a
component touching all classes, so $v''\in T$. This proves (a).

Let $\{i,j\}$ be a matched pair. By \eqref{eq:cclass}, $c_{ij}=5/4$. Let $Y$ be a
component other than $T$ touching $i$ and $j$, and $x\in Y$. Then $p_{xi}+p_{xj}=1$ and,
by \eqref{eq:fX}, $f_i(x)=1+3p_{xi}+p_{xj}=2+2p_{xi}$, so $p_{xi}=p_{xj}=\frac12$. By
Proposition~\ref{prop:cross}(d) the neighbours of $x$ in $N$ are among $i,j$, and by
harmonicity of $p$ as above, $x$ is adjacent to both $i$ and $j$ or to neither. By
\eqref{eq:cond}, in which $v'$ contributes $\frac14$,
\[
\frac54=\iv{i\sim j}+\frac14+\frac12\,\bigl|\{x\in U\setminus\{v'\}:x\sim i\}\bigr| .
\]
Hence either $i\sim j$, and $i,j$ have no neighbours in $U$ other than $v'$, or
$i\not\sim j$, and $i$ and $j$ have exactly two neighbours in $U\setminus\{v'\}$, which
are the same for both. By Proposition~\ref{prop:cross}(d), $i$ and $j$ have no further
neighbours in $N$. So $\{i,j\}$ is of type $(\beta)$ or $(\gamma)$.

A singleton $i$ has no neighbour in $N$ and exactly one neighbour in $U$, namely $v'$, by
Proposition~\ref{prop:cross}(c),(d). The number of singletons is even. We let the matched
pairs be sides and group the singletons into further sides, which are of type $(\alpha)$.
This proves (b).

(c) In $B-\{v,v'\}$ there are no edges between different classes, and every component of
$B[U]$ other than $T=\{v'\}$ has neighbours in only one class. Hence every connected
component of $B-\{v,v'\}$ meets only one class.
\end{proof}

\begin{proposition}\label{prop:four}
If $d=4$, then $B\cong\Ch{m}{e}$ for some $m\ge3$ and $e\in\{0,1,2\}$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:local} applies to every vertex of degree $4$. Call a set $\{w,w'\}$ of two
vertices of degree $4$ with $N(w)=N(w')$ a \emph{centre}; then $w\not\sim w'$, and by
Lemma~\ref{lem:local}(a) every vertex of degree $4$ lies in exactly one centre. The sets
$S_1,S_2$ of Lemma~\ref{lem:local}(b) for $w$ are the \emph{sides} of the centre.

\emph{Claim.} Let $\{w,w'\}$ be a centre, $S$ one of its sides, and $K$ the union of the
connected components of $B-\{w,w'\}$ that meet $S$. Then $K$ is the disjoint union of sets
$L_1=S,L_2,\dots,L_q$ of two vertices, for some $q\ge1$, such that, with
$L_0=\{w,w'\}$, the edges of $B$ with at least one end in $K$ are the four edges between
$L_{t-1}$ and $L_t$ for $1\le t\le q$ and possibly the edge joining the two vertices of
$L_q$.

We prove the claim by induction on $|K|$. If $S$ is of type $(\alpha)$ or $(\beta)$, then
$K=S$ and the claim holds with $q=1$. Let $S=\{s,s'\}$ be of type $(\gamma)$, with
$N(s)=N(s')=\{w,w',y,y'\}$. Then $S$ is a centre. Consider its side containing $w$, and
suppose it is $\{w,y^\circ\}$ with $y^\circ\in\{y,y'\}$. It is not of type $(\alpha)$ or
$(\beta)$ because $\deg(w)=4$. If it were of type $(\gamma)$, then $N(y^\circ)=N(w)$ with
$y^\circ\notin\{w,w'\}$, contradicting Lemma~\ref{lem:local}(a). Hence the sides of $S$
are $\{w,w'\}$ and $S'=\{y,y'\}$.

Let $K'$ be the union of the connected components of $B-S$ that meet $S'$. By
Lemma~\ref{lem:local}(c), applied to the centre $S$, $K'$ contains neither $w$ nor $w'$.
We show $K'=K\setminus S$. A connected component of $B-S$ meeting $S'$ is a connected
subgraph of $B-\{w,w'\}$ containing a vertex of $S'$, which is adjacent to $s$; hence it
lies in $K$. Conversely let $z\in K\setminus S$ and take a path from $z$ to $S$ in
$B-\{w,w'\}$. The vertex before the first vertex of $S$ on this path is a neighbour of
$S$ outside $S\cup\{w,w'\}$, so it lies in $S'$, and the path up to this vertex avoids
$S$. Hence $z\in K'$.

Thus $|K'|=|K|-2$, and by induction the claim holds for the centre $S$, its side $S'$ and
$K'$. Together with $N(s)=N(s')=\{w,w'\}\cup S'$ this gives the claim for $K$, with
$L_1=S$ and $L_{t+1}$ the $t$-th set of $K'$.

Now let $\{v,v'\}$ be the centre containing $v$, with sides $S_1,S_2$, and let $K_1,K_2$
be the corresponding sets of the claim. Since $B$ is connected, every connected component
of $B-\{v,v'\}$ contains a neighbour of $v$ or $v'$, so $V=\{v,v'\}\cup K_1\cup K_2$, and
$K_1\cap K_2=\emptyset$ by Lemma~\ref{lem:local}(c). By the claim, $B$ is a chain whose
layers are the sets of $K_1$ in reverse order, $\{v,v'\}$, and the sets of $K_2$.
\end{proof}

\section{Maximum degree three}\label{sec:three}

In this section $d=3$, so $k=5$, and the weights form a unit matching: either there is no
matched pair and $M=J+5I$, or there is one matched pair. By \eqref{eq:cclass} all $c_{ij}$
are less than $1$, so no two vertices of $N$ are adjacent. By
Proposition~\ref{prop:cross}(b),(c) and Lemma~\ref{lem:f}(c),
\begin{equation}\label{eq:rows3}
\text{for $x\in T$ the entries of $f(x)$ are integers $\ge2$ with sum $8$.}
\end{equation}

\begin{proposition}\label{prop:F}
If $d=3$ and there is a matched pair, then $B\cong F$.
\end{proposition}

\begin{proof}
Let $N=\{1,2,3\}$ with matched pair $\{2,3\}$. Then
\[
M=\begin{pmatrix}6&1&1\\1&5&2\\1&2&5\end{pmatrix},\qquad
c_{12}=c_{13}=\frac15,\qquad c_{23}=\frac{11}{15}.
\]
By Proposition~\ref{prop:cross}(c),(d) the singleton $1$ has exactly the neighbours $v$
and $x_1$.

\emph{The vertices $2$ and $3$ have degree $3$.} Suppose $\deg(2)=2$, so
$N(2)=\{v,x_2\}$. Then $2M_{22}-f_2(x_2)=8$ by Lemma~\ref{lem:f}(a), so $f_2(x_2)=2$.
But $f_2$ is harmonic at $x_2$. One neighbour of $x_2$ is the vertex $2$, where $f_2=5$,
and the at most two other neighbours are different from $v$, so $f_2\ge1$ there. Hence
the average of $f_2$ over the neighbours of $x_2$ is at least $7/3$, a contradiction. The same argument applies to $3$.

Hence $2$ has a neighbour $y_2\in U\setminus T$ and $3$ has a neighbour
$y_3\in U\setminus T$. By Proposition~\ref{prop:cross}(d) their components touch $2$ and
$3$, and since $2$ has only one neighbour outside $T\cup\{v\}$, there is exactly one
component $Y\ne T$. It contains $y_2$ and $y_3$, and these are the only vertices of $Y$
with a neighbour in $N$.

\emph{The values on $Y$ and $T$.} For $y\in Y$ we have $p_{y2}+p_{y3}=1$ and, by
\eqref{eq:fX}, $f_2(y)=2+3p_{y2}$. Since $0<p_{y2}<1$,
\begin{equation}\label{eq:thirds}
p_{y2}\in\{\tfrac13,\tfrac23\}\qquad(y\in Y).
\end{equation}
Let $x\in T$ and $y\in Y$. By \eqref{eq:mixed} the number
$p_xMp_y\T=f_3(x)+p_{y2}(f_2(x)-f_3(x))$ is an integer, so $f_2(x)\equiv f_3(x)\pmod 3$.
By \eqref{eq:rows3} both lie in $\{2,3,4\}$, so they are equal, and
\[
f(x)\in\{(4,2,2),\,(2,3,3)\}\qquad(x\in T).
\]
By \eqref{eq:fX}, $f_1(x)=1+5p_{x1}$. By \eqref{eq:xi}, $p_{x_1,1}=\frac35$ and
$p_{x_2,1}=p_{x_3,1}=\frac15$, so $f(x_1)=(4,2,2)$ and $f(x_2)=f(x_3)=(2,3,3)$. In
particular $x_1\notin\{x_2,x_3\}$, and $x_1$ is not adjacent to $2$ or $3$.

\emph{The component $T$.} Consider $f_1$, which takes the values $6,1,1$ at the vertices
$1,2,3$ and the values $4$ and $2$ on $T$, and is harmonic on $T$. Since $T$ is connected
and both values occur, there is an edge $xz$ in $T$ with $f_1(x)=4$ and $f_1(z)=2$. By
harmonicity $x$ has a neighbour with value greater than $4$; this can only be the vertex
$1$, so $x=x_1$. The neighbours of $z$ other than $x_1$ lie in $T\cup\{2,3\}$, and by
harmonicity their values sum to $2\deg(z)-4$. Since $f_1$ is $1$ at the vertices $2,3$
and at least $2$ on $T$, and $\deg(z)\le3$, this forces $N(z)=\{x_1,2,3\}$. Hence
$z=x_2=x_3$. Now $1$, $2$, $3$ have no neighbours in $T$
other than $x_1$ and $z$, and $z$ has no neighbours in $T$ other than $x_1$. If $T$ had a
further vertex, $x_1$ would be a cut vertex of $B$. Hence $T=\{x_1,z\}$.

\emph{The component $Y$.} Since $f_2(z)=f_3(z)$ and $M$ is symmetric in the indices $2,3$,
we have $p_{z2}=p_{z3}$, and both are $\frac25$ because $p_{z1}=\frac15$. By
\eqref{eq:cond}, $\frac{11}{15}=c_{23}=p_{z3}+p_{y_2,3}$, so $p_{y_2,3}=\frac13$ and
$p_{y_2,2}=\frac23$. In the same way $p_{y_3,2}=\frac13$. In particular $y_2\ne y_3$. The
function $y\mapsto p_{y2}$ is harmonic on $Y$ with value $1$ at the vertex $2$ and $0$ at
the vertex $3$, and by \eqref{eq:thirds} it takes only the values $\frac13$ and $\frac23$
on $Y$. Since $Y$ is connected, it has an edge $yy'$ with values $\frac23$ at $y$ and
$\frac13$ at $y'$. Then $y$ has a neighbour with a value greater than $\frac23$, which
must be the vertex $2$, so $y=y_2$; similarly $y'=y_3$. A further vertex of $Y$ with
value $\frac23$ has only neighbours with value $\frac23$ in $Y$, so the set of these
vertices would be separated from the rest of $B$ by $y_2$; similarly for the value
$\frac13$ and $y_3$. Hence $Y=\{y_2,y_3\}$.

\emph{Conclusion.} The vertices of $B$ are $v,1,2,3,x_1,z,y_2,y_3$ and the edges are
\[
v1,\ 1x_1,\ x_1z;\qquad 2y_2,\ y_2y_3,\ y_33;\qquad v2,\ v3,\ z2,\ z3 .
\]
This is the complete graph on $\{v,z,2,3\}$ with the edges $vz$ and $23$ replaced by paths
of length $3$, that is, $F$.
\end{proof}

\begin{proposition}\label{prop:D}
If $d=3$ and there is no matched pair, then $B\cong D$.
\end{proposition}

\begin{proof}
Here $M=J+5I$ and all classes are singletons. By Proposition~\ref{prop:cross}(c),(d),
$U=T$ and $N(i)=\{v,x_i\}$ for $i\in N=\{1,2,3\}$. By \eqref{eq:fX}, $f(x)=\one\T+5p_x$
for $x\in T$.

By \eqref{eq:rows3} every vertex of $T$ is of one of the following \emph{types}: type
$V_i$, where $f_i(x)=4$ and the other two entries are $2$, or type $U_{ij}=U_{ji}$, where
$f_i(x)=f_j(x)=3$ and the third entry is $2$. By \eqref{eq:xi} the vertex $x_i$ is of type
$V_i$; hence $x_1,x_2,x_3$ are distinct, and they are the only vertices of $T$ with a
neighbour in $N$. We use that each $f_j$ is harmonic on $T$, that $f_j(j)=6$ and that
$f_j(i)=1$ for $i\in N$, $i\ne j$.

\emph{The vertex $x_i$ is the only vertex of type $V_i$.} A vertex $x\ne x_i$ of type
$V_i$ has all its neighbours in $T$, where $f_i\le4$; so all its neighbours are of type
$V_i$. Then the vertices of type $V_i$ other than $x_i$ would be separated from the rest
of $B$ by $x_i$.

\emph{Neighbours of a vertex of type $U_{ij}$.} Let $x$ be of type $U_{ij}$ and
$\{i,j,l\}=\{1,2,3\}$. Its neighbours lie in $T$, where $f_l\ge2=f_l(x)$, so they all
have $f_l=2$. Hence every neighbour of $x$ is of type $U_{ij}$ or is $x_i$ or $x_j$.

\emph{Neighbours of $x_i$.} Let $j\ne i$. The neighbour $i$ of $x_i$ has $f_j(i)=1$, and
the other neighbours lie in $T$, where $f_j\ge2=f_j(x_i)$. By harmonicity, exactly one
neighbour of $x_i$ in $T$ has $f_j=3$ and the others have $f_j=2$. A neighbour of
$x_i$ in $T$ is not of type $V_i$ by the first step, not of type $V_j$ or $V_l$, where
$f_j$ or $f_l$ equals $4$, and not of type $U_{jl}$ by the second step. So the neighbours
of $x_i$ in $T$ are of types $U_{ij}$ and $U_{il}$. Hence $x_i$ has
exactly one neighbour $m_{ij}$ of type $U_{ij}$ and exactly one neighbour $m_{il}$ of type
$U_{il}$, and no other neighbours in $T$.

\emph{Conclusion.} The neighbours of $m_{ij}$ are $x_i$, with $f_i=4$, possibly $x_j$,
with $f_i=2$, and vertices of type $U_{ij}$, with $f_i=3=f_i(m_{ij})$. By harmonicity
$m_{ij}\sim x_j$, so $m_{ij}=m_{ji}$. Any further vertex of type $U_{ij}$ has neighbours
only of type $U_{ij}$ or equal to $m_{ij}$, since $x_i$ and $x_j$ have no other neighbour
of this type; so these vertices would be separated from the rest of $B$ by $m_{ij}$. Hence
$T=\{x_1,x_2,x_3,m_{12},m_{13},m_{23}\}$ and $N(m_{ij})=\{x_i,x_j\}$. Thus $B$ is the
complete graph on $\{v,x_1,x_2,x_3\}$ with every edge subdivided once.
\end{proof}

\section{Proofs of the theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:graphs}]
By Lemma~\ref{lem:blocks}, $\Jac(G)$ is the direct sum of the Jacobians of the blocks of
$G$, and $8\Jac(G)=0$ if and only if the Jacobian of every block is annihilated by $8$.
The Jacobians of the listed graphs are annihilated by $8$ and are given in
Table~\ref{tab:jac}, by Propositions~\ref{prop:small} and~\ref{prop:chain}.

Conversely, let $B$ be a block of $G$ other than $K_2$ with $8\Jac(B)=0$, and let $d$ be
its maximum degree. If $d=2$, then $B$ is a cycle $C_n$ with $n\mid8$, so $B$ is $C_4$ or
$C_8$. If $d\ge3$, then $d\le7$, and $B=K_8$ if $d=7$, by Lemma~\ref{lem:deg}. For
$3\le d\le6$, either $d=3$ and $B$ is $\Ch{2}{1}$ or $\Ch{2}{2}$, by
Lemmas~\ref{lem:shapes} and~\ref{lem:excl}, or Proposition~\ref{prop:cross} applies and
$d\le4$. Then $B$ is a chain if $d=4$, by Proposition~\ref{prop:four}, and $B$ is $F$ or
$D$ if $d=3$, by Propositions~\ref{prop:F} and~\ref{prop:D}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:groups}]
For a profile $(h,a,u)$ call $2h-u$ its \emph{defect}; it is additive under direct sums.

\emph{Necessity.} Let $G$ be a graph with Jacobian $(\Z/8)^h\times(\Z/4)^a\times
(\Z/2)^u$. By Theorem~\ref{thm:graphs} every block of $G$ is in Table~\ref{tab:jac}. The
last column of the table shows that the defect of every block is $0$ or at least $2$: for
the chains, $2m-4$ with $m$ even and $2m-6$ with $m$ odd are even and nonnegative, and
$2m-2\ge2$ and $2m-3\ge3$ for odd $m\ge3$. Hence $2h-u$ is a sum of integers each of which
is $0$ or at least $2$, so $2h-u\ge0$ and $2h-u\ne1$.

\emph{Sufficiency.} Let $u\le2h$ and $u\ne2h-1$, and write $u=2t+\epsilon$ with
$\epsilon\in\{0,1\}$. If $\epsilon=0$, then $t\le h$; if $\epsilon=1$, then $u\le2h-3$ and
$t\le h-2$. Take
\[
a\ \text{copies of }C_4,\qquad h-t-2\epsilon\ \text{copies of }C_8,\qquad
t\ \text{copies of }K_{2,4}=\Ch{3}{0},\qquad \epsilon\ \text{copies of }D,
\]
and identify one vertex of each copy to a single vertex; if there are no copies at all,
take the graph with one vertex. The result is a connected simple graph with these blocks.
Their profiles are $(0,1,0)$, $(1,0,0)$, $(1,0,2)$ and $(2,0,1)$, so by
Lemma~\ref{lem:blocks} the profile of its Jacobian is
$(h-t-2\epsilon+t+2\epsilon,\;a,\;2t+\epsilon)=(h,a,u)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:known}]
Both parts are special cases of Theorem~\ref{thm:groups}.
\end{proof}

\begin{remark}
The graph $D$ in the construction may be replaced by the chain $\Ch{3}{2}$, which has the
same Jacobian $\Z/2\times(\Z/8)^2$ and only six vertices. The graphs constructed in the
proof have cycle rank $|E|-|V|+1=h+a+u$, which is the smallest possible value, since the
Jacobian of a graph of cycle rank $g$ is generated by $g$ elements \cite{BHN97}.
\end{remark}

\begin{remark}\label{rem:odd}
The hypothesis $8\Jac(G)=0$ cannot be replaced by a hypothesis on the $2$-primary part of
$\Jac(G)$. Let $G$ consist of two vertices $0$ and $y$ joined by six paths of length $2$
and one path of length $3$; it is $2$-connected. Let $g_1,\dots,g_6$ be the generators at
the middle vertices of the short paths and $g,g'$ those at the inner vertices of the long
path, in the order from $0$. With root $0$, the relations \eqref{eq:pres} give $g'=2g$,
$g_y=3g$, $2g_i=g_y$, and at $y$, after subtracting the others,
$g+g_1+\dots+g_6=0$. In terms of $t=g_1-g$ and $d_i=g_i-g_1$ they become $g=2t$,
$2d_i=0$ and $20t+d_2+\dots+d_6=0$, so that
\[
\Jac(G)\cong(\Z/2)^4\times\Z/40 .
\]
The $2$-primary part of this group is $\Z/8\times(\Z/2)^4$, which violates the
inequality $u\le2h$ of Theorem~\ref{thm:groups}.
\end{remark}

\subsection*{Acknowledgments}
The authors extend special thanks to Luca Labardini, who was instrumental in the original
architecture of the AI research agent cosecant.ai.

\end{document}